\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,graphicx}
\usepackage[left=1.0in,right=1.0in,top=.92in,bottom=.95in]{geometry}
\usepackage[hidelinks]{hyperref}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15
\hypersetup{pdftitle={Cold sound with static odd elasticity and the noise of auxiliary stresses},pdfauthor={Mark Gladden - Astra 6.2 Ultra},pdfsubject={Mathematical physics: open quantum systems},pdfkeywords={odd elasticity, acoustic fluctuations, Gaussian quantum reservoirs, Weyl polynomials, stress spectral density, nonequilibrium noise}}
\newtheorem{theorem}{Theorem}[section]

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\HH}{\operatorname{Im}_{\rm H}}
\newcommand{\dd}{\mathrm{d}}

\newcommand{\half}{\tfrac12}
\title{Cold sound with static odd elasticity\\and the noise of auxiliary stresses}
\author{Mark Gladden - Astra 6.2 Ultra\\[-1pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Can a solid perform work in a quasistatic strain cycle while its acoustic modes retain vacuum-scale fluctuations? In a two-dimensional driven Gaussian model, a canonical auxiliary field relaxes on the inverse-square-wave-number time scale. It produces a finite static odd modulus but contributes only bounded displacement variance, while the acoustic vacuum variance grows as the inverse wave number. We identify a perturbation that bypasses this slow response. On a stable momentum shell, every real finite Weyl polynomial in first spatial gradients of the auxiliary field has strictly positive connected zero-frequency noise if any Wick-degree kernel of degree at least two survives at zero total momentum. The homogeneous quadratic quotient has dimension nine. An inversion-symmetric quartic interaction gives a positive-definite coefficient of squared wave number in the direct force-noise matrix at second order in the coupling. Replacing the first-gradient passive bath by a second-gradient bath preserves the static odd modulus but narrows the sound linewidth; the auxiliary displacement variance then grows as the inverse square of the wave number at the exhibited parameters. Neither perturbative test decides whether a nonlinear cold phase exists.
\end{abstract}

\section{What a slow strain cycle measures}
Consider a long-wavelength longitudinal and transverse displacement, controlled independently by two weak forces. A nonzero work integral around a slow closed loop detects an antisymmetric static stiffness, or odd elasticity \cite{scheibner}. Does this necessarily raise the noise seen by a phonon of that wavelength? The answer depends on the time required for the loop. A mode of wave number $k$ oscillates in time of order $k^{-1}$. A controller with relaxation time of order $k^{-2}$ can follow the loop and yet fail to follow the phonon. The two measurements are illustrated in Figure~\ref{fig:cold}. The force noise of the controller must be included in this argument. Retardation of the force by itself does not settle the variance.

We give a local Gaussian model realizing this separation. Its static odd coefficient is nonzero, but its acoustic variance is that of the leading reciprocal vacuum modes. A second issue then appears. An acoustic strain can couple directly to the \emph{products} of fast controller gradients. Such a coupling need not pass through the slow filter. Whether the induced force noise vanishes is a question about unsymmetrized two-time spectra of these products, not their equal-time variances. A single complex helicity of vacuum noise can make one product exactly dark while leaving others noisy. We show that coupling to a passive sound channel removes this protection on the stated real auxiliary stress algebra.

Section~\ref{sec:response} distinguishes a genuinely circulatory acoustic pole from a quasistatic odd modulus. Section~\ref{sec:model} constructs the second without the first. Sections~\ref{sec:spectra}--\ref{sec:poly} identify the stress quotient and its positive spectral form. Sections~\ref{sec:inverse} and \ref{sec:repair} test inversion and enhanced gradient conservation as protection mechanisms. Throughout, a fast shell is a bounded spatial momentum annulus separated from zero. The continuum model uses a spatial ultraviolet regularization and fixed conserved zero modes. We use $C_{qq}(k)=\int S_{qq}^{\rm sym}(k,\omega)\,\dd\omega/(2\pi)$ for the equal-time symmetrized covariance. Cold means $O(k^{-1})$ displacement covariance in the infrared, not thermal equilibrium or an exactly pure coupled state.

\section{Two bounds when the acoustic response itself is odd}\label{sec:response}
Use mass-weighted physical coordinates $u$ and conjugate applied forces. Write $S$ for the symmetrized displacement spectrum, $G$ for the retarded response and $\HH G=(G-G^\dagger)/(2i)$. Retaining $\hbar$ in this section, positivity of the greater and lesser spectra and the commutator formula for the retarded response give
\[
 S\pm\hbar\HH G\succeq0,\qquad
 N\pm\hbar\HH D\succeq0,\qquad D=G^{-1},\quad N=DSD^\dagger .
\]
The second pair follows by congruence. These are stationary fluctuation inequalities, not detailed balance \cite{fleming,clerk}. In a basis diagonalizing $\HH G$, each diagonal entry of $S$ dominates the absolute value of the corresponding eigenvalue times $\hbar$. Thus $\tr S\ge\hbar\|\HH G\|_1$. The use of collocated response matters: a change of output coordinates without the conjugate change of forces can create apparent non-Hermiticity even in a passive oscillator.

Suppose that $G=R/(\delta+i\Gamma)+B$ for $|\delta|=|\omega-\omega_0|\le\Lambda$. Put $A=\HH R$ and $H=(R+R^\dagger)/2$. The imaginary part of the pole is $(\delta A-\Gamma H)/(\delta^2+\Gamma^2)$. Integrating the reverse triangle inequality gives
\begin{align}
 \int_{-\Lambda}^{\Lambda}\!\frac{\dd\delta}{2\pi}\tr S
 &\ge \frac{\hbar\|A\|_1}{2\pi}\log(1+\Lambda^2/\Gamma^2)
 -\frac{\hbar\|H\|_1}{\pi}\arctan(\Lambda/\Gamma)
 -\frac{\hbar}{2\pi}\int_{-\Lambda}^{\Lambda}\!\|\HH B\|_1\,\dd\delta .
 \label{eq:wing}
\end{align}
The logarithm comes from the wings of the pole, not its central Lorentzian peak. Saturation of the trace inequality by the algebraic spectrum $\hbar|\HH G|$ would not, by itself, exhibit a local bath.

For a concrete application, take $\Gamma=\Gamma(k)>0$ with $\Gamma/k\to0$ and
\[
 D=k^2 M-\omega^2 I-2i\Gamma\omega I,\qquad
 M=\begin{pmatrix}a&-o\\o&b\end{pmatrix},\qquad
 a,b>0,\quad 0<4o^2<(a-b)^2.
\]
Write $\lambda_1<\lambda_2$ for the eigenvalues, $c_j=\sqrt{\lambda_j}$ and $\Delta=\lambda_2-\lambda_1$. The spectral projectors are $(\lambda_2I-M)/\Delta$ and $(M-\lambda_1I)/\Delta$. Each has $\|\HH P_j\|_1=2|o|/\Delta$. The four simple poles have real parts $\pm\sqrt{k^2\lambda_j-\Gamma^2}$ and residues $\mp P_j/[2\sqrt{k^2\lambda_j-\Gamma^2}]$. On intervals of radius $\epsilon k$ about these real parts, with fixed sufficiently small $\epsilon$, each other pole has size $O(k^{-2})$ and integrates to $O(k^{-1})$. Summing \eqref{eq:wing} yields
\begin{equation}
 \tr C_{uu}(k)\ge
 \frac{2\hbar |o|}{\pi\Delta k}\left(\frac1{c_1}+\frac1{c_2}\right)
 \log\frac{k}{\Gamma}-O(k^{-1}).
 \label{eq:wing2}
\end{equation}
For $(a,b,o)=(4,1,0.8)$ the coefficient at $\hbar=1$ is $0.28424933$. This lower bound does not require white stress noise. It forbids a cold \emph{trace} for a persistent circulatory pole of this kind. It does not imply universal two-dimensional melting: $\log(1/k)/k$ is infrared integrable in two dimensions for an ordinary power-law linewidth.

For comparison let $\Gamma=\gamma k^2/2$. Assume that $N(k,0)/k^2$ tends to a real symmetric $N_0$ and the same finite matrix is the uniform leading noise on both sound windows. The static inequalities give $\det N_0\ge\hbar^2 o^2$; using this same matrix at resonance is an additional regularity assumption. Let $v_j,w_j$ be right and left eigenvectors with $w_j^Tv_l=\delta_{jl}$. On the two resonances of branch $j$, the scalar oscillator integral for white forcing is $1/(2\gamma\lambda_j k^4)$. Off-diagonal modal terms do not have overlapping poles and are of lower order for regular noise. The resonant trace coefficient is consequently
\begin{equation}
 \tr(WN_0),\qquad W=\sum_j\frac{\|v_j\|^2}{2\gamma\lambda_j}w_jw_j^T,
 \qquad \tr(WN_0)\ge2\hbar|o|\sqrt{\det W}.
 \label{eq:white}
\end{equation}
In the exactly white effective theory this is the full coefficient of $k^{-2}$. The inequality is arithmetic--geometric mean on $W^{1/2}N_0W^{1/2}$, with equality at $N_0=\hbar|o|\sqrt{\det W}\,W^{-1}$. In the example with $\gamma=1/2$ the sharp value is $60/\sqrt{4669}$. This is an optimum of the regular effective theory, not an assertion that a white force alone gives a quantum dilation of the viscous response.

Without regularity, adding the two determinant inequalities for $N\pm\hbar\HH D$ gives $\det N\ge\hbar^2(o^2k^4-4\Gamma^2\omega^2)$. Hence the product of the noise along $w_j$ and its real unit perpendicular is at least $\|w_j\|^2\hbar^2o^2 k^4(1-o(1))$ near a sound pole. To state the tradeoff without assuming smooth noise, use the exact scalar response $h_j=(\lambda_j k^2-\omega^2-2i\Gamma\omega)^{-1}$ of $y_j=w_j^Tu$. Average with weight $|h_j|^2$ on the union of two windows of half-width $\sqrt{k\Gamma}$ about $\pm c_j k$, normalizing their total weight to one. With measure $\dd\omega/(2\pi)$ their unnormalized mass is $(1+o(1))/(4c_j^2 k^2\Gamma)$. The determinant bound holds uniformly on the windows, and Cauchy--Schwarz preserves the product bound under this common average. If $\operatorname{var}(y_j)\le C_0\hbar/(c_j k)$, nonnegativity outside the windows bounds the average of $w_j^TN w_j$ above by $4 C_0\hbar c_j k\Gamma(1+o(1))$. The average perpendicular noise divided by $k^2$ must therefore grow at least as $k/\Gamma$. This is a window-averaged constraint, not a pointwise lower bound on perpendicular noise.

In the comparison with $2\Gamma=\gamma k^2$, the real matrix $\hbar |o| k^2\sqrt{\det W_\omega}\,W_\omega^{-1}$, $W_\omega=\operatorname{Re}(G^\dagger G)$, saturates the odd determinant floor. Adding the passive term $\hbar\gamma k^2|\omega|I$ meets both spectral constraints. Its squeeze axes vary with frequency. On $5\times10^{-4}\le k\le5\times10^{-2}$, numerical integration is consistent with $k^{-1}\log(1/k)$ rather than $k^{-2}$ growth; this is not a local bath realization. Conversely, local gradient jumps proportional to $q_1-iq_2$ and $q_j+i p_j$, with rates $o>0,d>0$ and a diagonal positive elastic Hamiltonian, give a completely positive Markov example: the diagonal $q,p$ drifts each gain $-dk^2I$, the $q$-to-$p$ drift is $-k^2M$, and the displacement variance has a $k^{-2}$ term.

The white-force benchmark is sensitive to attenuation: keeping the $k^2N_0$ force but replacing $\gamma k^2$ by constant friction or by $\gamma k^{3/2}$ gives displacement traces of order one or $k^{-3/2}$, respectively, instead of $k^{-2}$. These are effective countercontrols, not proposals for a new vacuum reservoir.

There is a further distinction between finite Gaussian Markov dynamics and an oscillator continuum. For a finite set of quadratures with drift and diffusion symbols $A,D_N$ analytic at the ray origin, the stationary Lyapunov system is finite and analytic on a ray. If it is invertible for nonzero $k$, its solution is meromorphic there and at the ray origin by the adjugate formula. For physical Hermitian displacements the symmetrized covariance satisfies $C_{uu}(-\mathbf k)=C_{uu}(\mathbf k)^T$, so its trace is even in the signed ray variable. If \eqref{eq:wing2} makes it unbounded, it must have an even pole of order at least two on that ray. The covariance-symbol method is established \cite{zhang}; the even-pole observation is not peculiar to odd elasticity. The construction below does not have a finite Markov representation of its passive \emph{vacuum noise}. Its leading sound residues are Hermitian, unlike those in~\eqref{eq:wing2}.

\section{A cold Gaussian construction}\label{sec:model}
Set $\hbar=\rho=1$. Let $q,p$ be a canonical displacement-momentum pair in two dimensions, and let $r=(X,P)^T$ be a second canonical field with $[r_a(x),r_b(y)]=iJ_{ab}\delta(x-y)$, $J_{12}=1=-J_{21}$. For $k=|\mathbf k|>0$ and $n=\mathbf k/k$, use the real Fourier quadratic form (opposite wave vectors are paired)
\begin{equation}
 H_0=\half\left(p^Tp+k^2 q^TKq+\Omega k^2 r^Tr+2gk^2 q^Tr\right),
 \qquad K=c_T^2 I+(c_L^2-c_T^2)nn^T .
 \label{eq:Ham}
\end{equation}
We take $c_L>c_T>0$, $\Omega,\kappa,\gamma,\omega_c>0$, $g\ne0$, and $c_T^2>g^2/\Omega$. Completing the square proves positivity and identifies the derivative coupling $g\sum_\alpha\partial_\alpha q\cdot\partial_\alpha r$. Uniform $q$ and $r$ shifts are independent. Local gradient jumps $\sqrt\kappa\,\partial_\alpha(X+iP)$ give auxiliary drift $k^2(\Omega J-\kappa I)$ and symmetrized diffusion $\kappa k^2I$ at $g=0$, leaving covariance $I/2$. The jumps are active relative to the coupled Hamiltonian. Freeze the spatial zero modes instead of assigning them stationary oscillator distributions.

The displacement feels a passive zero-temperature stress bath. Its retarded and symmetrized kernels are scalars times $I$:
\[
 d=-i\gamma k^2\omega\frac{\omega_c}{\omega_c-i\omega},
 \qquad n_p^{\rm sym}=\gamma k^2|\omega|\frac{\omega_c^2}{\omega_c^2+\omega^2}.
\]
They can be realized by oscillator continua at each site coupled to $\partial_\alpha q_i$, with positive oscillator energies $\half[\Pi^2+\nu^2(Y-c_\nu\partial_\alpha q_i/\nu^2)^2]$ and a Drude Ohmic spectral density. The square includes the static counterterm. Temporal memory does not make the coupling spatially nonlocal. No finite white-noise approximation to the passive bath will be used.

\begin{theorem}\label{thm:cold}
In the long-wavelength stable sector of \eqref{eq:Ham}, the normalized quasistatic inverse displacement response has odd coefficient $g^2\kappa/(\kappa^2+\Omega^2)$. At sound frequencies its leading stiffness is $K$. In the sound polarization basis, $kC_{qq}\to\operatorname{diag}(1/(2c_L),1/(2c_T))$. The auxiliary part of $C_{qq}$ remains bounded.
\end{theorem}
\begin{proof}
Put $\ell=k^2$, $R=[(\kappa\ell-i\omega)I-\Omega\ell J]^{-1}$ and $D_0=\ell K-\omega^2 I+dI$. The equations are $D_0q+g\ell r=f$ and $R^{-1}r-g\ell Jq=\eta$. Taking the Schur complement gives
\begin{align}
 D &=D_0+g^2\ell^2 RJ, & G&=D^{-1},\nonumber\\
 N_{\rm aux}&=g^2\kappa\ell^3RR^\dagger,&
 S_{qq}&=G(n_p^{\rm sym}I+N_{\rm aux})G^\dagger. \label{eq:G}
\end{align}
At $\omega=0$ we obtain
\[
 \frac{D}{k^2}=K-\frac{g^2\Omega}{\kappa^2+\Omega^2}I+
 \frac{g^2\kappa}{\kappa^2+\Omega^2}J,\qquad
 N_{\rm aux}=\frac{g^2\kappa}{\kappa^2+\Omega^2}k^2I .
\]
Thus $o_{\rm stat}=g^2\kappa/(\kappa^2+\Omega^2)$, and the odd spectral floor is saturated. The odd work magnitude around a loop of displacement area $\mathcal A$ is $2|o_{\rm stat}| k^2|\mathcal A|$, but a quasistatic loop requires $\omega_{\rm cycle}\ll k^2$. At $\omega=ck$ the auxiliary correction to $D_0$ is $i(g^2/c)k^3J+O(k^4)$. Its leading part is Hermitian and off diagonal in the sound basis. The passive and auxiliary symmetrized forces are of orders $k^3$ and $k^4$ on these windows, respectively.

The two separated sound pole pairs have frequencies $\pm c_j k+O(k^3)$ and widths $\gamma k^2/2+o(k^2)$. This follows by expanding \eqref{eq:G} near each simple eigenvalue of $K$: the off-diagonal term first enters its scalar Schur complement at $O(k^4)$. Around each peak $|G_{jj}|^2$ has leading form $[4c_j^2 k^2((\omega\mp c_jk)^2+(\gamma k^2/2)^2)]^{-1}$. Summing both peaks with measure $\dd\omega/(2\pi)$ gives $1/(2c_jk)$ from $n_p^{\rm sym}$ and the finite constant $g^2\kappa/(2\gamma c_j^4)$ from auxiliary noise.

There is another finite auxiliary contribution from $\omega=k^2u$. On this scale the mechanical equation reduces to $q=-gK^{-1}r$ for the auxiliary-driven solution. Substituting into the canonical first-order equation on slow time gives the drift $A_s=J(\Omega I-g^2K^{-1})-\kappa I$. Its eigenvalues are $-\kappa\pm i\sqrt{(\Omega-g^2/c_L^2)(\Omega-g^2/c_T^2)}$. If $V$ solves $A_sV+VA_s^T+\kappa I=0$, the slow covariance is $g^2K^{-1}VK^{-1}$. The Drude pole remains gapped and stable.

For clarity, one may first restrict the scaled slow and sound variables to windows of radius $L$, then take $L$ large. Outside these windows the rational transfer factors have the usual Lorentzian tails. For $Lk^2<|\omega|\ll k$, $R=O(1/|\omega|)$ and $G=O(k^{-2})$, giving auxiliary integral $O(1/L)$. In the $O(k)$ frequency region bounded away from the slow band and the sound peaks, the auxiliary integrand is bounded, except for the Lorentzian wings, whose omitted area is $O(1/L)$. Above a sufficiently large multiple of $k$, $G=O(\omega^{-2})$ and $R=O(\omega^{-1})$, so that the auxiliary integral is $O(k)$. The passive integral after multiplication by $k$ has only the sound peaks left: its intermediate integral away from the peaks is $O(1)$ before multiplication by $k$, and the normalized omitted peak tails are $O(1/L)$. The separated poles give diagonal leading terms. This proves the limits.
\end{proof}
At $(c_L,c_T,g,\Omega,\kappa,\gamma,\omega_c)=(2,1,2/5,1,3/5,1/2,10)$ the odd modulus is $0.0705882$, the softening is $0.117647$ and the Hamiltonian margin is $0.84$. The predicted slow and resonant auxiliary trace contributions are $0.08873457$ and $0.10200000$. Frequency integration at $k=0.0003$ gives $0.19073459$ for their sum and $0.75002735$ for $k\tr C_{qq}$, versus the limit $0.75$. A six-quadrature check at $k=0.03,0.003,0.0003$ gave positive minimum eigenvalues of the stationary covariance plus $iJ_6/2$, with $J_6$ the full canonical commutator matrix. At the smallest $k$ the minimum was $1.29\times10^{-7}$ (quadrature error estimate $2.03\times10^{-8}$); this is a numerical check, not a certified error bound. A lattice control using $\ell=4\sum_\alpha\sin^2(k_\alpha/2)$ and elastic matrix $\ell I+3 vv^T$, $v_\alpha=\sin k_\alpha$, has the same positive Hamiltonian margin in units of $\ell$. All 6560 nonzero samples on an $81$ by $81$ endpoint-inclusive grid were stable (opposite zone edges represent the same lattice momenta). This finite grid is not a proof of all-zone stability. A fixed relaxation gap instead makes $R(0)=O(1)$, so the normalized odd stiffness is $O(k^2)$ and vanishes. Finite controller occupancy does not change the powers if bounded at $k=0$; a thermal occupation of the soft controller need not be bounded. The Gaussian result at zero temperature has finite two-dimensional infrared displacement variance.

\begin{figure}[!htbp]
 \centering\includegraphics[width=\linewidth]{figures/cold.pdf}
 \caption{\small A slow cycle and the cold Gaussian limit. The loop in A is schematic: its enclosed area sets the quasistatic work, not the displacement variance. In B each point is the full frequency integral at one wave number for the parameters of Section~\ref{sec:model}. The dashed line is $1/(2c_L)+1/(2c_T)=3/4$, not a fit. The vertical axis is expanded around this limit.}\label{fig:cold}
\end{figure}

\section{Why squared vacuum noise is not classical noise}\label{sec:spectra}
The scalar stress $B=\sum_{\alpha,a}(\partial_\alpha r_a)^2$ is a useful example before the general theorem. A cubic Hamiltonian $\lambda\int(\operatorname{div}q)B$ gives an external longitudinal force proportional to $ik_i B$. To second order the induced force-noise coefficient is the connected zero-frequency spectrum of $B$, times $\lambda^2 k_i k_j$. It cannot be computed by squaring the \emph{symmetrized} elementary noise \cite{shnirman}. In particular the uncoupled auxiliary vacuum will give zero for this particular stress.

At the displayed parameters the continuum drift is stable for $3/5\le |p|\le5/4$, the range containing the stress controls below. With $x=|p|^2$, the eight leading Hurwitz minors of the Drude drift characteristic polynomial have strictly positive Bernstein coefficients on $[9/25,25/16]$. This checks the example, not arbitrary parameters. On the fast shell write $p$ for wave vector and $\nu$ for frequency, $\ell=|p|^2$, and $S(p,\nu)=\int e^{i\nu t}\langle r(p,t)r(-p,0)^T\rangle\,\dd t$. Below $S$ always denotes this \emph{greater} spectrum. Take $R,G,D_0$ at $(p,\nu)$ as in Section~\ref{sec:model}. Put $e=(1,-i)^T$ and $P=I+iJ=ee^\dagger$. Directly solving the two block equations gives the auxiliary transfer matrices and spectrum:
\begin{align}
 T_p&=g\ell R JG, & T_a&=R-g^2\ell^2 RJGR,\nonumber\\
 S(p,\nu)&=n_pT_pT_p^\dagger+\kappa\ell T_a P T_a^\dagger,
 & n_p&=\gamma\ell(|\nu|+\nu)\frac{\omega_c^2}{\omega_c^2+\nu^2}.
 \label{eq:greater}
\end{align}
For $\nu>0$ the passive contribution alone is strictly positive definite, since $g\ne0$, $\ell>0$ and $R,J,G$ are invertible on a stable real-frequency shell. For $\nu<0$ the passive term vanishes and the remaining matrix has complex rank at most one. For large negative $\nu$ its \emph{real part} nevertheless has rank two: uniformly on a compact shell, $T_a=iI/\nu+O(|\nu|^{-2})$ and $\operatorname{Re} S=\kappa\ell I/\nu^2+O(|\nu|^{-3})$. Hence a sufficiently high but finite compact box gives positive lower bounds for $S$ on its positive-frequency leg and $\operatorname{Re} S$ on its negative-frequency leg. This frequency overlap, not a positivity principle for arbitrary baths, drives the result.

For a real symmetric $2$ by $2$ matrix $Q$, the pointwise Wick contraction is
\[
 F_Q=\tr[Q S(p,\nu)Q S(-p,-\nu)^T]\ge0 .
\]
Indeed it is the trace of the product of two positive matrices after one positive matrix is conjugated by $Q$. Momentum inversion changes neither spectrum in this model. Write $A=S(p,\nu)$ and $B_-=S(-p,-\nu)^T$. If $A\succeq aI$ and $\operatorname{Re} B_-\succeq bI$ with $a,b>0$, then
\begin{equation}
 F_Q\ge a\,\tr(Q^2 B_-)=a\,\tr(Q^2\operatorname{Re} B_-)\ge ab\|Q\|_F^2.
 \label{eq:coer}
\end{equation}
The middle equality needs a \emph{real} $Q$. The imaginary part of the Hermitian matrix $B_-$ is antisymmetric and drops out against real symmetric $Q^2$.

At $p=(1,0)$, $\nu=1/2$, with the parameters of Section~\ref{sec:model}, the exact determinant of the positive passive matrix is $1638400000000/2878405934776601$ and the determinant of the negative real part is
\[
 \frac{584231930934142411210556250000}{8285220725357158210103777113201}.
\]
Both traces are positive. For $Q=I$ the contraction itself is the nonzero rational number
\[
 F_I=\frac{355408469177647089820416000000}{8285220725357158210103777113201}.
\]
Thus a compact neighborhood already proves strictly positive noise for the scalar stress. The fixed-momentum frequency integral $(2/\pi)\int_0^\infty F_I\,\dd\nu$ is $0.03680773$ at $|p|=1$. This is not an annulus integral. Conversely at $g=0$ all spectra are proportional to $P$, and $PP^T=0$. The scalar stress is dark despite a nonzero symmetrized covariance of the auxiliary vacuum.

\section{The stress quotient and its positive form}\label{sec:poly}
\begin{theorem}\label{thm:main}
Fix an open annulus $0<p_-<|p|<p_+<\infty$ whose closure lies in the stable sector of the continuum Gaussian model above. In a local Hermitian Weyl polynomial with real coefficients of finite degree in $F_{\alpha a}=\partial_\alpha r_a$, project every field to this shell. Subtract constants and decompose into Wick degrees. If any degree $m\ge2$ has a nonzero symmetrized kernel on $\sum_{j=1}^m p_j=0$, its connected zero-frequency, zero-wave-vector stress noise is strictly positive. The zero-momentum spectral form is positive definite on every finite-dimensional real stress space after quotient by constants and zero kernels. For homogeneous quadratics with their mean subtracted, the quotient has dimension nine.
\end{theorem}

\begin{proof}
First consider degree two. The coefficient tensor $C_{\alpha a,\beta b}$ is symmetric in the combined indices. Its symbol on opposite momenta is $Q_{ab}(p)=\sum C_{\alpha a,\beta b}p_\alpha p_\beta$. The kernel of the map from coefficient tensors to symbols is one-dimensional: it is antisymmetric in the spatial pair and in the auxiliary pair. One can see this by substituting $F_{\alpha a}=p_\alpha t_a$ in all ten quadratic monomials: the images span every monomial of bidegree $(2,2)$ in $p,t$, a nine-dimensional space. The relation is
\[
 \det F=\partial_xX\,\partial_yP-\partial_yX\,\partial_xP .
\]
Products here are Weyl ordered. The relation integrates to a boundary term, since the antisymmetrized mixed spatial derivatives cancel upon integration by parts. The quotient identifies with $\mathrm{Sym}^2(\mathbb R^2_{\rm space})\otimes\mathrm{Sym}^2(\mathbb R^2_{\rm aux})$. A nonzero quotient polynomial $Q(p)$ cannot vanish on an open annulus. Combining \eqref{eq:coer} on a finite box with Wick's rule and the positive integration measure proves the quadratic assertion. It tests all cross-correlations, not just the variances of a chosen basis.

For arbitrary degree, Wick order using equal-time symmetrized contractions of the shell field. For a Gaussian quantum process this subtracts all internal pairings in a Weyl monomial. More explicitly, the expectation of a product of two Wick-ordered Weyl exponentials has only the cross term in the exponential, with one source from each time and their ordered greater covariance between them. Expanding in the two source vectors gives zero unless the two degrees agree, and gives the sum of the $m!$ cross pairings when both are $m$. This reasoning needs multi-time Gaussianity, not just a Gaussian one-time marginal.

After symmetrizing the combined momentum and index slots, the nonzero kernel of Wick degree $m$ has the form $i^m T(p_1,\ldots,p_m)$ for a real tensor $T$. All legs have exactly one spatial derivative, and equal-time contractions in forming lower Wick degrees preserve real coefficients. The common phase cancels in the spectral quadratic form. The fixed-total-frequency and fixed-total-momentum Wick integral is therefore a positive constant times the integral of
\[
 T^\dagger\bigl(S(p_1,\nu_1)\otimes\cdots\otimes S(p_m,\nu_m)\bigr)T,
 \qquad \sum p_j=0,\quad\sum\nu_j=0 ,
\]
in a consistent slot convention. It is nonnegative throughout. Each spectral matrix is Hermitian positive semidefinite; we have kept the ordered covariance and have not replaced it by a symmetrized noise spectrum.

The open annulus admits open sets of constrained momenta: take pairs of opposite momenta for even $m$, or an equilateral triad and pairs for odd $m\ge3$, then vary the first $m-1$ momenta slightly. A polynomial nonzero on the conservation plane cannot vanish on all such sets. Restrict to a compact neighborhood on which $\|T\|$ is bounded below. Choose $m-1$ positive frequencies in a compact interval with negative sum of sufficiently large magnitude. By \eqref{eq:greater} each positive-frequency matrix is bounded below by $a_j I$, and the real part of the negative-frequency matrix is bounded below by $b I$ for some $a_j,b>0$ throughout a sufficiently small box. The negative-frequency matrix need not dominate $bI$ as a complex matrix. Replace only the first $m-1$ factors by their scalar lower bounds, retaining the last matrix $S_m\succeq0$. For each fixed multi-index $I$ on the first $m-1$ legs, the last-leg slice $T_I$ is real, so $T_I^TS_mT_I=T_I^T(\operatorname{Re} S_m)T_I\ge b\|T_I\|^2$. Summing gives the lower bound $b(\prod_{j<m}a_j)\|T\|^2$. Its integral on this positive-measure box is positive. The form is finite: on the stable closed shell every elementary spectrum is uniformly bounded and integrable in frequency (its tail is $O(|\nu|^{-2})$). Bounding one factor in supremum norm and integrating the others in $L^1$ controls the constrained convolution. Different Wick degrees are orthogonal and so cannot cancel. Degree one has no shell momentum at zero external momentum. Applying the result to each real linear combination gives positive definiteness on the stated quotient. On the unit sphere in finite dimension the resulting continuous form has a strictly positive minimum, with no parameter-independent bound implied.
\end{proof}

\paragraph{A shell integral.}
In the orthonormal basis $E_0=I/\sqrt2$, $E_1=\operatorname{diag}(1,-1)/\sqrt2$, $E_2=\bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)/\sqrt2$, index the nine quotient coordinates by $(s,t)$ for space and auxiliary quadratics. Their Gram matrix on $\mathcal S=\{3/4<|p|<5/4\}$ has entries
\begin{align*}
 \mathcal G_{st,uv}&=\int_{\mathcal S}\frac{\dd^2p}{(2\pi)^2}
 (p^TE_s p)(p^TE_u p)\,\frac{2}{\pi}\int_0^\infty
 \operatorname{Re}_{\rm sym}\tr\!\left[E_t S(p,\nu)E_v S(p,-\nu)^T\right]\dd\nu .
\end{align*}
Here $\operatorname{Re}_{\rm sym}$ takes the real part and symmetrizes $t,v$. The factor $2/\pi$ includes both frequency signs and two pairings. Figure~\ref{fig:stress}A displays all nine eigenvalues; their six values at the displayed precision (numerical multiplicities in parentheses) are $0.00036440$ (2), $0.00070279$ (1), $0.01055989$ (1), $0.01063482$ (2), $0.01075941$ (1) and $0.02128146$ (2).
The relative Frobenius change between $(6,12)$ and $(10,20)$ radial/angular rules with adaptive frequency integration is $2.11\times10^{-11}$. At the single point $(p,\nu)=((1,0),1/2)$ the three internal quadratic Gram eigenvalues are instead $0.00702813,0.61703444,0.64766692$. An integrated nine-direction form and a pointwise three-direction form are different observables. Neither numerical comparison replaces the finite-box proof.

Only \emph{real finite polynomials in first spatial gradients of the auxiliary field} enter Theorem~\ref{thm:main}. Complex frequency-dependent vertices, mixed derivative parity, time derivatives, joint displacement or bath stresses, and nonpolynomial constitutive laws are not controlled by this proof. A colored controller without the stated bandwidth overlap might invalidate the box argument. The coercivity constants can collapse as $g,\kappa,\gamma$ or a vertex coefficient is taken to zero. No lower bound in terms of the odd modulus alone follows.

\begin{figure}[!htbp]
 \centering\includegraphics[width=\linewidth]{figures/stress.pdf}
 \caption{\small Two different stress observables. A shows the spectrum of the nine-dimensional quadratic Gram matrix $\mathcal G$ integrated over $3/4<|p|<5/4$ with the $(10,20)$ spatial rule and adaptive frequency quadrature. B locates the momenta of the cubic point witness of Section~\ref{sec:inverse} on the line $p_y=0$. Two coincide at $3/5$, outside the shaded annulus, while $-6/5$ lies inside. B gives no integrated cubic noise coefficient.}\label{fig:stress}
\end{figure}

\section{Simultaneous inversion does not protect the sound modes}\label{sec:inverse}
The cubic interaction $(\operatorname{div}q)\sum F_{\alpha a}^2$ is odd under simultaneous inversion $(q,p,r)\mapsto(-q,-p,-r)$. It is not necessary for the effect. Write
\[
 b=\sum_{\beta j}(\partial_\beta r_j)^2,\qquad
 c=\sum_{\alpha i}(\partial_\alpha q_i)(\partial_\alpha r_i).
\]
The Weyl-ordered quartic $\lambda\int cb\,\dd^2x$ preserves translations, independent uniform field shifts, simultaneous inversion and diagonal proper rotations. Differentiating with respect to a displacement of real polarization $f\in\mathbb R^2$ at external wave-vector direction $n$ gives a factor of the external wave number multiplying the cubic auxiliary stress $(\sum_{\alpha i}n_\alpha f_i\partial_\alpha r_i)b$. With its common $i^3$ phase removed the symmetric kernel is
\begin{align}
 T^{(f)}_{abc}=\tfrac13\big[&
 (n\cdot p_1)(p_2\cdot p_3) f_a\delta_{bc}
 +(n\cdot p_2)(p_1\cdot p_3) f_b\delta_{ac}\nonumber\\
 &+(n\cdot p_3)(p_1\cdot p_2) f_c\delta_{ab}\big].
 \label{eq:cubic}
\end{align}
For the point witness in Figure~\ref{fig:stress}B, take $p_1=p_2=(3/5,0)$, $p_3=(-6/5,0)$, $n=(1,0)$, and $\nu_1=\nu_2=1/2$, $\nu_3=-1$. The three scalar momentum prefactors coincide and are nonzero. For any nonzero $f$, \eqref{eq:cubic} does not vanish (contract its auxiliary indices against three copies of $f$). The two positive passive spectra are invertible and the negative real spectrum is positive definite: at the specified parameters their determinants, respectively, are approximately $0.00610$ and $0.02042$. The eigenvalues of the real two-direction Gram matrix of this single tensor contraction are $0.01527098$ and $0.02284636$. A positive neighborhood, not the measure-zero triad itself, contributes in a shell containing these momenta. This illustrative triad is \emph{not} in the preceding $3/4<|p|<5/4$ annulus. For any open annulus in the stable sector, the polynomial argument in Theorem~\ref{thm:main} gives positivity separately. Proper rotational covariance supplies every direction $n$.

Consequently the direct displacement-force block of the joint slow-field kernel has at order $\lambda^2$
\[
 N^{\rm gen}_{ij}(\mathbf k,0)=\lambda^2 k^2\Phi_{ij}(n)+o(k^2),
 \qquad \Phi(n)\succ0 .
\]
The two triad eigenvalues are not estimates for $\Phi$, which includes the $3!$ pairings and two independent frequency and momentum integrals. At $g=0$ every greater spectrum is proportional to $ee^\dagger$, and contracting \eqref{eq:cubic} with $e^{\otimes3}$ vanishes since $e^Te=0$. The all-fast linear Wick correction has no external zero-momentum mode. The quartic witness thus also distinguishes a quantum vacuum cancellation from a classical temperature model.

Joint elimination of the fast sector can add cross and auxiliary noise as well. On the acoustic cone a direct induced auxiliary force has an external derivative and reaches the displacement force through $gk^2R=O(k)$. Its induced variance after transmission is therefore $O(k^4)$, and cross terms with the direct force are at most $O(k^3)$ at this order. These cannot cancel the $O(k^2)$ block on the cone. This power counting is not valid unchanged in the strict static limit. For a finite shell and the specified Drude bath the connected composite correlation is regular at zero frequency (the elementary vacuum cusp gives an integrable long-time tail of order $t^{-2}$ on the shell). Keeping the original acoustic linewidth, mode $j$ then acquires at this effective linear order
\[
 C^{\rm gen}_{jj}(k)\sim \frac{\lambda^2\Phi_{jj}}{2\gamma c_j^2 k^2}.
\]
The ratio of induced noise to passive acoustic vacuum noise grows as $\lambda^2\Phi_{jj}/(\gamma c_j k)$. At fixed shell this is a relevant perturbation of the Gaussian cold point. In the resulting defect-free, uniformly stable Gaussian acoustic theory in two dimensions, a positive $k^{-2}$ term gives logarithmic relative displacement variance and algebraic positional correlations. This is not a calculation of dislocation proliferation.

\paragraph{A bounded realization of the vertex.}
On a finite lattice put $u_{\alpha i}=D_\alpha r_i$, $b=\sum u_{\alpha i}^2$, with finite differences, and define
\[
 Z_{\alpha i}=D_\alpha q_i+\frac{g}{c_T^2}u_{\alpha i}
                 +\frac{\lambda}{2c_T^2}\{b,u_{\alpha i}\}.
\]
The local Hamiltonian with terms
\[
 \half\sum p_i^2+\tfrac12c_T^2\sum Z_{\alpha i}^2+
 \tfrac12(c_L^2-c_T^2)(\operatorname{div}_D q)^2+
 \half(\Omega-g^2/c_T^2)b
\]
(summed over sites, with $p_i$ the mechanical momentum) is bounded below by zero: every square has a nonnegative coefficient and $\Omega-g^2/c_T^2>0$. At $\lambda=0$ it is the corresponding difference Hamiltonian. In commuting variables its increments are $\lambda c b+g\lambda b^2/c_T^2+\lambda^2 b^3/(2c_T^2)$. At nonzero $\lambda$, ordering can generate lower-degree terms, including quadratic terms of order $\lambda^2$. But the highest-degree stress in \eqref{eq:cubic} is unchanged; lower Wick degrees cannot cancel its positive form. With small enough lattice spacing the difference symbols converge to the continuum symbols on a compact neighborhood of the witness. Its strictly positive matrix margin thus persists there; in a periodic box the side length must also be large enough to sample constrained triads in that neighborhood. This does not apply the real-kernel theorem to forward-difference phases throughout the Brillouin zone. The lattice has its point group rather than continuum rotation symmetry. Bounded energy does not prove a normal nonlinear stationary state, material-frame objectivity or uniform control over the infrared flow.

\section{A higher-gradient bath weakens the cooling}\label{sec:repair}
Polynomial shifts are an established protection mechanism for certain higher-gradient field theories \cite{griffin}. A weak symmetry of an open generator under affine shifts is not sufficient to prohibit white force noise. For example a Hermitian first-gradient jump changes by a real constant under an affine displacement, which leaves its dissipator unchanged. A stronger candidate repair is to require another spatial divergence in the passive bath force by using a second-gradient bath. This is a local kernel comparison, not a definition of global affine charges on the periodic box. Both the noise \emph{and} the damping change:
\[
 d^{(2)}=-i\gamma k^4\omega\,\frac{\omega_c}{\omega_c-i\omega},
 \qquad n_{p,2}^{\rm sym}=\gamma k^4|\omega|
                  \frac{\omega_c^2}{\omega_c^2+\omega^2}.
\]
The critical controller and static odd modulus are unchanged. On a sound pole the controller force noise remains $g^2\kappa k^4/c_j^2+o(k^4)$ while the passive linewidth has lost two powers of $k$. The controller also changes this new leading linewidth.

To see this, let $a=c_j^2$ and $b$ be the other eigenvalue of $K$. Set $z=\kappa k^2-i\omega$, $s=-g^2\Omega k^6/(z^2+\Omega^2k^4)$ and $t=g^2k^4 z/(z^2+\Omega^2k^4)$. In the sound basis the determinant is
\[
 (ak^2-\omega^2+d^{(2)}+s)(bk^2-\omega^2+d^{(2)}+s)+t^2 .
\]
Near $\omega=\sqrt a\, k+d_j k^3-i\eta_j k^4$ divide by the nonresonant factor. The $k^4$ real and $k^5$ imaginary coefficients in this Schur complement give
\[
 2\sqrt a\,d_j=\frac{g^2}{a}\left(\Omega-\frac{g^2}{b-a}\right),\qquad
 \eta_j=\frac{\gamma}{2}+\frac{g^2\kappa}{a^2}
                  \left(\Omega-\frac{g^2}{b-a}\right).
\]
These are nondegenerate branch formulas; they do not assert stability for every parameter choice. At the example parameters $d_L=79/7500$, $d_T=142/1875$ and $\eta_L=801/3125$, $\eta_T=4261/12500$ are positive. Integrating the auxiliary noise across the two peaks of width $\eta_jk^4$ yields
\[
 \lim_{k\to0}k^2 C_{jj}^{\rm aux}=\frac{g^2\kappa}{4\eta_j c_j^4},
\]
which is $0.00585206$ longitudinally and $0.07040601$ transversely. The slow controller part stays finite. The passive variance is positive and cannot remove the divergence. As a control, embedding the Drude \emph{retarded} term in a first-order memory coordinate and driving only the auxiliary block gives a finite Lyapunov system for $C^{\rm aux}$. At $k=0.01$ and $0.005$, 70-digit solves give the scaled diagonal pairs $(0.00585298,0.07042670)$ and $(0.00585229,0.07041118)$, with relative residuals $1.28\times10^{-73}$ and $4.84\times10^{-73}$ before rounding. No white approximation to passive vacuum noise is involved. Figure~\ref{fig:bath} compares the two bath choices for the same controller. The failure is a balance of noise with linewidth, not failure of static odd response.

\begin{figure}[!htbp]
 \centering\includegraphics[width=\linewidth]{figures/bath.pdf}
 \caption{\small Changing the passive bath changes the linewidth. A compares the auxiliary contribution, rescaled by $k^2$, using first-gradient frequency integrals (circles) and second-gradient Lyapunov covariances (triangles). Only the latter approaches the positive dashed trace limit. B separates its longitudinal and transverse entries at finite $k$ and in the analytic limit. This control concerns the Gaussian model; it does not compute a stationary state for the nonlinear perturbation.}\label{fig:bath}
\end{figure}

\section{Interpretation}
Active odd elasticity \cite{scheibner,cosserat}, reservoir-engineered directionality \cite{wang}, and nonequilibrium quantum noise inequalities \cite{fleming} already have independent constructions. Effective generation of noise that dominates a driven scaling regime also has precedents \cite{marino}. Here the Gaussian model separates work in a cycle slower than sound from noise at acoustic frequencies. Its limitation is more specific than the observation that extra noise is symmetry allowed. The greater spectrum is complex rank one at negative frequency, but on a finite box it is positive on \emph{real} polarizations; at positive frequency the passive channel fills both helicities. This excludes a dark nontrivial zero-momentum kernel throughout the finite real auxiliary stress algebra specified in Theorem~\ref{thm:main}. It neither excludes all other algebraic constraints nor assigns an effective temperature from the odd modulus. Whether a different cooling architecture, a symmetry involving the entire bath, or a genuinely nonlinear fixed point avoids the perturbation is unanswered.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.2 Ultra and other generative AI tools assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}